\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools}
\usepackage[letterpaper,hmargin=1.05in,vmargin=0.92in]{geometry}
\usepackage[unicode,colorlinks=true,linkcolor=black,citecolor=black,urlcolor=black]{hyperref}
\hypersetup{pdftitle={A positive Pauli threshold for the toric code at every erasure rate below one half},pdfauthor={Yan Ru Pei},pdfkeywords={toric code, qubit loss, erasure, error threshold, minimum-weight decoding, percolation, BK inequality}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F_2}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\T}{\mathbb T}
\newcommand{\one}{\mathbf 1}
\newcommand{\cB}{\mathcal B}
\newcommand{\cZ}{\mathcal Z}
\newcommand{\cG}{\mathcal G}
\newcommand{\cU}{\mathcal U}
\newcommand{\eu}{\mathrm{e}}

\newcommand{\conn}{\leftrightarrow}
\newcommand{\dc}{\mathbin{\square}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\,#1}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\title{A positive Pauli threshold for the toric code\\at every erasure rate below one half}
\author{Yan Ru Pei\\[2pt]\small Independent researcher, USA}
\date{December 9, 2026}
\begin{document}
\maketitle
\begin{abstract}
We consider Kitaev's toric code on the \(L\times L\) torus when every qubit is erased, that is, lost at a known location, independently with probability \(e\), and every remaining qubit suffers an independent Pauli error whose \(X\) and \(Z\) components each occur with probability at most \(p\). We prove that for every \(e<1/2\) there is \(p_0(e)>0\) such that, for \(p<p_0(e)\), minimum-weight decoding with erased qubits at zero weight, and therefore maximum-likelihood decoding, fails with probability at most \(aL^2\eu^{-\kappa L}\). One can take \(p_0(e)=1/(64\chi(e)^2)\), where \(\chi(e)\) is the mean cluster size of bond percolation on \(\Z^2\) at density \(e\). For \(e>1/2\), if erased qubits carry uniformly random Pauli errors, no decoder succeeds with probability larger than \(1/2+o(1)\). Previous rigorous bounds for erasures combined with Pauli errors sum over the cycles of the lattice in an annealed way; for the toric code the published bound reaches \(e<1/3\), and the same annealed count over self-avoiding polygons would reach \(e<1/\mu_2\approx0.379\), with \(\mu_2\) the connective constant of \(\Z^2\). The proof contracts the erased clusters, splits the failure cycle into simple cycles of the contracted multigraph and counts these with the van den Berg--Kesten inequality, which applies because a simple cycle visits distinct clusters. Kesten's exponential decay of subcritical clusters on \(\Z^2\) closes the count. The same argument gives a positive threshold at every erasure rate below \(p_c(H)\) for cycle codes covered by a transitive graph \(H\) whose distance grows faster than the logarithm of the code length.
\end{abstract}
\section{Introduction and main results}\label{sec:intro}

Lost or leaked qubits are often detected and located; a located loss is an \emph{erasure}. We ask whether Kitaev's toric code~\cite{kitaev} keeps a positive threshold for Pauli errors at every erasure rate at which it can still store information.

Qubits sit on the \(2L^2\) edges of the torus \(\T_L\). Each is erased independently with probability \(e\), and the erased set \(R\) is known to the decoder. Given \(R\), the non-erased qubits suffer i.i.d.\ Pauli errors with an \(X\) component with probability \(p_X\) and a \(Z\) component with probability \(p_Z\); let \(p:=\max(p_X,p_Z)\). Errors on erased qubits may have any law; in the \emph{standard erasure model} they are uniformly random Paulis. The \emph{minimum-weight decoder with erasures} corrects the \(Z\) part by a chain \(C\) with the observed syndrome that minimizes \(|C\setminus R|\), and the \(X\) part in the same way on the dual torus (Section~\ref{sec:setting}). Let \(\chi(e)\) be the mean size of the open cluster of the origin for bond percolation on \(\Z^2\) with density \(e\), finite for \(e<1/2\) by Kesten's theorem~\cite{kesten}.

\begin{theorem}\label{thm:main}
Let \(0\le e<1/2\) and \(0\le p\le 1/2\) satisfy
\begin{equation}\label{eq:condition}
8\sqrt{p(1-p)}\;\chi(e)<1,
\end{equation}
which holds in particular whenever \(p<1/(64\chi(e)^2)\). Then there are \(a,\kappa>0\), depending only on \(e\) and \(p\), such that for every \(L\ge4\) the minimum-weight decoder with erasures fails with probability at most \(aL^2\eu^{-\kappa L}\). The same bound holds for the maximum-likelihood decoder of any fully specified law of the errors on erased qubits. Consequently, for every \(e\in[0,1/2)\), the minimum-weight and maximum-likelihood thresholds are at least
\begin{equation}\label{eq:pstar}
p_*(e):=\tfrac12\Bigl(1-\sqrt{1-\tfrac{1}{16\chi(e)^2}}\Bigr)\;\ge\;\frac{1}{64\,\chi(e)^2}\;>\;0 .
\end{equation}
\end{theorem}

Here the threshold of a decoder at erasure rate \(e\) is the supremum of the \(p\) at which its failure probability tends to \(0\) as \(L\to\infty\). For \(p\le1/2\), \eqref{eq:condition} is equivalent to \(p<p_*(e)\), because \(p(1-p)\) increases on \([0,1/2]\) and \(p_*(1-p_*)=1/(64\chi^2)\); and \(p_*\ge p_*(1-p_*)\). The threshold region does not extend beyond \(e=1/2\); this is the familiar fact that erasures alone destroy the code above the bond percolation threshold~\cite{sbd}, and we include a short proof.

\begin{proposition}\label{prop:converse}
In the standard erasure model, for every \(e>1/2\), every law of the errors on non-erased qubits, every \(L\ge4\) and every decoder, the probability of successful decoding is at most \(\tfrac12+2L^2\exp\bigl(-c(1-e)(\lfloor L/2\rfloor-1)\bigr)\), with \(c(\cdot)>0\) as in Lemma~\ref{lem:kesten}.
\end{proposition}

The proof uses the square lattice only through two facts: subcritical clusters are small, and nontrivial cycles are long. It therefore extends to cycle codes, the CSS codes whose \(X\)-checks are the vertex stars of a graph (Section~\ref{sec:cycle}).

\begin{corollary}\label{cor:cycle}
Let \(H\) be an infinite, connected, vertex-transitive graph of degree \(\Delta\), and let \(G_t\) be finite loopless multigraphs covered by \(H\), carrying cycle codes with \(Z\)-distance \(d_t\) and \(n_t\) qubits, \(d_t/\ln n_t\to\infty\). Let \(0\le e<p_c(H)\) and \(0\le q\le1/2\) satisfy \(2\Delta\sqrt{q(1-q)}\,\chi_H(e)<1\), with \(\chi_H(e)\) the mean cluster size on \(H\). If qubits are erased independently with probability \(e\) and, given the erasures, the \(Z\) components of the errors on non-erased qubits are independent with probabilities at most \(q\), then minimum-weight decoding of the \(Z\) errors, with erased qubits at zero weight, succeeds with probability tending to one.
\end{corollary}

Instances are the toric code (\(H=\Z^2\)), the string side of the \(d\)-dimensional toric code (\(H=\Z^d\), any \(e<p_c(\Z^d)\)), and toric codes on the hexagonal or triangular lattice, where both sides are cycle codes, of \(H\) and of its dual \(H^*\), and the erasure range becomes \(e<\min\{p_c(H),p_c(H^*)\}\).

\paragraph{Context.} Stace, Barrett and Doherty showed that the toric code tolerates \(50\%\) loss in the absence of other errors and computed the Pauli threshold as a function of the loss rate~\cite{sbd}; their decoder merges checks around erased qubits into superplaquettes and runs minimum-weight matching on the resulting graph, with superedge weights that depend on how many qubits two superplaquettes share~\cite[p.~3]{sbd}. In their Fig.~3 a quadratic fit through thresholds at loss rates up to \(0.4\) ``extrapolates through \((p_{\mathrm{loss}},p_t)=(0.5,0)\)''. Duality estimates~\cite{ohzeki} and coherent-information computations~\cite{ckm} (Table~III there, loss rates up to \(0.45\)) refine the curve. All of this is numerical.

At \(e=0\), Dennis, Kitaev, Landahl and Preskill proved a positive threshold for minimum-weight decoding by counting self-avoiding polygons~\cite[\S V.B--C]{dklp}. With erasures, Dumer, Kovalev and Pryadko proved that CSS codes with generators of weight at most \(w\) and distance \(d\ge D\ln n\) are decodable when \((w-1)\Upsilon_{\mathrm{CSS}}(e,p)\le \eu^{-1/D}\), \(\Upsilon_{\mathrm{CSS}}(e,p)=e+2(1-e)\sqrt{p(1-p)}\)~\cite[Theorem~2]{dkp}. For the toric code (\(w=4\), \(D=\infty\)) this gives \(e\le1/3\) as \(p\to0\), and the authors compare it with the true erasure threshold \(1/2\)~\cite[p.~4]{dkp}. Aitchison et al.\ bound decay rates of matching decoders under disordered noise when \(\mu_2 B[P]<1\), \(B[P]\) the averaged Bhattacharyya coefficient and \(\mu_2\approx2.638\) the connective constant of \(\Z^2\), the growth constant of self-avoiding walks (\(\kappa\) in~\cite[eq.~(49)]{aitchison}); erasure channels are explicitly excluded there~\cite[p.~9]{aitchison}, and inserting \(B=e+2(1-e)\sqrt{p(1-p)}\) would give \(e<1/\mu_2\approx0.379\). Both bounds are annealed: they sum \(\E[\rho^{|\gamma\setminus R|}]=(e+(1-e)\rho)^{|\gamma|}\), \(\rho=2\sqrt{p(1-p)}\), over cycles \(\gamma\) of the lattice, so a cycle crossing an erased cluster is counted once per route through it, and the routes cost nothing. Run with the self-avoiding polygon count of~\cite{dklp}, the subexponential factor being controlled by the Hammersley--Welsh bound~\cite{hw}, the same annealed argument covers every \(e<1/\mu_2\approx0.379\). We found no rigorous result covering \(1/\mu_2\le e<1/2\).

\paragraph{Idea of the proof.} Contract every erased cluster to a vertex; the contracted multigraph \(G/R\) is the superplaquette graph of~\cite{sbd}. If \(C\) is a minimum-weight correction of the error \(E\), the non-erased part of \(E+C\) is an even subgraph of \(G/R\) and splits into simple cycles of \(G/R\). When erased clusters are small, one of these lifts to a nontrivial cycle of the torus, and minimality of \(C\) forces at least half of its non-erased edges to be erroneous, as in~\cite{dklp}. A simple cycle of \(G/R\) visits \emph{distinct} clusters, so the van den Berg--Kesten inequality~\cite{bk} bounds the expected number of such cycles of length \(m\) by \(L^2\eu^{-sL}(4\eu^s\chi_s(e))^m\), with \(\chi_s\) a weighted susceptibility that is finite by Kesten's exponential decay~\cite{kesten}. Summed against \(\rho^m\), this converges when \(4\rho\chi(e)<1\), which is~\eqref{eq:condition}: the erasures enter through \(\chi(e)\), finite up to \(1/2\), instead of a factor \(e\) per step. Section~\ref{sec:remarks} checks the cases \(e=0\), \(e\ge1/2\) and correlated erasures.

\paragraph{Credits.} The minimality step and the Peierls-type sum are those of~\cite{dklp}, and the annealed bound we improve on is that of~\cite{dkp}. The probabilistic inputs are the van den Berg--Kesten inequality~\cite{bk}, Kesten's theorem~\cite{kesten}, and on general graphs the sharpness theorems of Menshikov~\cite{menshikov} and Aizenman--Barsky~\cite{ab}, extended to quasi-transitive graphs, with exponential decay of the cluster size, by Antunovi\'c and Veseli\'c~\cite{av} after Aizenman and Newman~\cite{an}; see also~\cite{dct}. The covering framework follows Woolls and Pryadko~\cite{wp}.

\section{Setting}\label{sec:setting}

\paragraph{The torus and its cycles.} Fix \(L\ge4\), let \(V=(\Z/L\Z)^2\) and let \(Q\) be the nearest-neighbour edges of the torus \(\T_L=(V,Q)\); \(|V|=L^2\), \(|Q|=2L^2\). For a plaquette (unit square) \(p\), \(\partial p\) denotes its four edges, and \(\mathrm{star}(v)\) the four edges at \(v\). Chains (subsets of \(Q\)) are vectors of \(\F^Q\); their sum is the symmetric difference, and \(a\cdot b:=|a\cap b|\bmod2\). The boundary \(\partial c\subseteq V\) of a chain is the set of vertices of odd degree in \(c\); \(\cZ:=\ker\partial\) is the space of even subgraphs (\emph{cycles}), \(\cB:=\operatorname{span}\{\partial p\}\subseteq\cZ\) and \(\cB^*:=\operatorname{span}\{\mathrm{star}(v)\}\). Let \(c_1\) be the horizontal edges joining \((L-1,b)\) to \((0,b)\), \(c_2\) the vertical edges joining \((a,L-1)\) to \((a,0)\), \(h_1\) the horizontal edges of the row \(b=0\), and \(h_2\) the vertical edges of the column \(a=0\).

\begin{lemma}\label{lem:homology}
A cycle \(z\in\cZ\) lies in \(\cB\) if and only if \(z\cdot c_1=z\cdot c_2=0\).
\end{lemma}

\begin{proof}
Each \(\partial p\) meets \(c_j\) in \(0\) or \(2\) edges, so \(\cB\subseteq\ker\Phi\) for \(\Phi\colon\cZ\to\F^2\), \(z\mapsto(z\cdot c_1,z\cdot c_2)\), and \(\Phi(h_1)=(1,0)\), \(\Phi(h_2)=(0,1)\). Now \(\dim\cZ=|Q|-|V|+1=L^2+1\), and \(\dim\cB=L^2-1\): a set of plaquettes with zero total boundary contains, with each plaquette, its neighbours across every edge, so it is empty or everything. Hence \(\dim\ker\Phi=L^2-1=\dim\cB\).
\end{proof}

Let \(\varpi\colon\Z^2\to V\) be reduction modulo \(L\) and \(\cU:=\{\pm(1,0),\pm(0,1)\}\). As \(L\ge3\), each edge \(\{v,v'\}\) determines a unique \(u\in\cU\) with \(v'=v+u\), so a walk \((v_0,\dots,v_k)\) lifts from any \(\tilde v_0\in\varpi^{-1}(v_0)\) to the walk \(\tilde v_t:=\tilde v_{t-1}+u_t\) in \(\Z^2\), \(u_t\) representing \(v_t-v_{t-1}\). For a closed walk \(\omega\), \([\omega]\in\cZ\) denotes the chain of edges it traverses an odd number of times.

\begin{lemma}\label{lem:lift}
For a closed walk \(\omega=(v_0,\dots,v_k)\), \(\tilde v_k-\tilde v_0=Lw\) with \(w\in\Z^2\) and \([\omega]\cdot c_j\equiv w_j\pmod 2\). In particular \([\omega]\notin\cB\) implies \(w\ne0\), and a closed lift implies \([\omega]\in\cB\).
\end{lemma}

\begin{proof}
If \(X_t\) is the first coordinate of \(\tilde v_t\), then \(\lfloor X_t/L\rfloor\) changes, by \(\pm1\), exactly at traversals of edges of \(c_1\). So \(w_1\) is the signed number of these traversals, \(\equiv[\omega]\cdot c_1\pmod 2\); similarly for \(c_2\). Conclude with Lemma~\ref{lem:homology}.
\end{proof}

Let \(r:=\lfloor L/2\rfloor-1\ge1\), \(\Lambda_n:=\{a\in\Z^2:|a|_\infty\le n\}\) and \(\partial\Lambda_n:=\{a:|a|_\infty=n\}\). For \(y\in V\) let \(\iota_y(a):=y+a\) on \(\Lambda_r\), \(B_r(y):=\iota_y(\Lambda_r)\), and \(G_y\) the subgraph of \(\T_L\) induced on \(B_r(y)\).

\begin{lemma}\label{lem:boxes}
\textup{(i)} \(\iota_y\) is an isomorphism from the subgraph of \(\Z^2\) induced on \(\Lambda_r\) onto \(G_y\). \textup{(ii)} If \(|a|_\infty<r\), all neighbours of \(\iota_y(a)\) lie in \(B_r(y)\). \textup{(iii)} A walk in \(B_r(y)\) starting at \(\iota_y(a_0)\) lifts from \(\tilde y+a_0\), \(\tilde y\in\varpi^{-1}(y)\), to \(\tilde y+\iota_y^{-1}(v_t)\); so a closed walk in \(B_r(y)\) has its chain in \(\cB\).
\end{lemma}

\begin{proof}
For \(a,a'\in\Lambda_r\), each coordinate of \(a-a'\) lies in \([-(L-2),L-2]\), so it is \(0\) if it is \(\equiv0\), and \(\pm1\) if it is \(\equiv\pm1\pmod L\). This gives (i); (ii) is clear; (iii) follows from (i) by induction on \(t\), and Lemma~\ref{lem:lift}.
\end{proof}

\paragraph{Code, noise and decoders.}\label{sec:model} The toric code~\cite{kitaev} has stabilizer generators \(A_v=\prod_{f\in\mathrm{star}(v)}X_f\) and \(B_p=\prod_{f\in\partial p}Z_f\). A Pauli operator up to phase is a pair \((x,z)\in\F^Q\times\F^Q\), and it is a stabilizer if and only if \(x\in\cB^*\) and \(z\in\cB\). An error \((E_X,E_Z)\) has syndrome \(\partial E_Z\) and \(\delta E_X\), the plaquettes containing an odd number of edges of \(E_X\).

Let \(e\in[0,1]\) and let \(\pi\) be a law on \(\{I,X,Y,Z\}\). (N1) The erased set \(R\subseteq Q\) contains each edge independently with probability \(e\) and is known to the decoder. (N2) Given \(R\), the Paulis on non-erased qubits are i.i.d.\ with law \(\pi\). (N3) The Paulis on erased qubits have an arbitrary joint law, which may depend on \(R\) and on the other errors; in the \emph{standard erasure model} they are i.i.d.\ uniform and independent of everything else given \(R\). Let \(p_X:=\pi(X)+\pi(Y)\), \(p_Z:=\pi(Z)+\pi(Y)\), \(p:=\max(p_X,p_Z)\); for independent \(X\) and \(Z\) flips with probability \(q\), \(p=q\), and for depolarizing noise of rate \(q\), \(p=2q/3\).

A decoder maps \(R\) and the syndrome, with independent randomness, to a correction \((C_X,C_Z)\) with \(\partial C_Z=\partial E_Z\), \(\delta C_X=\delta E_X\); it \emph{succeeds} if \(E_X+C_X\in\cB^*\) and \(E_Z+C_Z\in\cB\). The \emph{minimum-weight decoder with erasures} chooses \(C_Z\) minimizing \(|C\setminus R|\) subject to \(\partial C=\partial E_Z\), and \(C_X\) minimizing \(|C\setminus R|\) subject to \(\delta C=\delta E_X\), with ties broken by any rule. Computing \(C_Z\) is a minimum \(T\)-join problem with unit weights on the graph \(G/R\) of Section~\ref{sec:decomposition}, solvable in polynomial time~\cite{ej}. For a fully specified law of the error, the \emph{maximum-likelihood decoder} maximizes the conditional probability of success given \(R\) and the syndrome, so it fails with at most the probability of any decoder.

The dual torus has a vertex per plaquette and an edge \(f^*\) for each \(f\in Q\), joining the two plaquettes containing \(f\); it is an \(L\times L\) torus, on which \(\delta E_X\) is the boundary of \(E_X^*\), \(\cB^*\) is spanned by the dual plaquette boundaries \(\mathrm{star}(v)^*\), and \(R^*\) is i.i.d.\ with density \(e\). So the \(X\) part of the decoder is its \(Z\) part on the dual torus, with \(p_X\) in place of \(p_Z\), and the decoder fails with at most the sum of the failure probabilities of the two parts.

\paragraph{Percolation.} Let \(P_e\) be Bernoulli bond percolation on \(\Z^2\) with density \(e\), \(C(0)\) the open cluster of the origin, \(\tau_e(a):=P_e(0\conn a)\), \(\theta_e(n):=P_e(0\conn\partial\Lambda_n)\), \(\chi_s(e):=\sum_{a\in\Z^2}\tau_e(a)\eu^{s|a|_1}\) and \(\chi(e):=\chi_0(e)=E_e|C(0)|\).

\begin{lemma}[Kesten]\label{lem:kesten}
For \(0\le e<1/2\) there is \(c=c(e)>0\) with \(\theta_e(n)\le2\eu^{-cn}\) for all \(n\ge1\). Hence \(\chi_s(e)\le1+\sum_{n\ge1}16n\,\eu^{-(c-2s)n}<\infty\) for \(0\le s<c/2\), and \(\eu^s\chi_s(e)\downarrow\chi(e)\) as \(s\downarrow0\).
\end{lemma}

\begin{proof}
Kesten~\cite[Theorem~2, (1.7), p.~42]{kesten}: for any \(p<\frac12\) there is \(C_1(p)>0\) such that for all \(n\) the open cluster of the origin reaches Euclidean distance \(n\) with probability at most \(2\eu^{-C_1(p)n}\). Vertices of \(\partial\Lambda_n\) are at distance at least \(n\); take \(c=C_1(e)\). Then use \(\tau_e(a)\le\theta_e(|a|_\infty)\) for \(a\ne0\), \(|\partial\Lambda_n|=8n\), \(|a|_1\le2|a|_\infty\), and dominated convergence.
\end{proof}

On \(\Z^2\) Kesten's theorem suffices; in general the corresponding statements are the sharpness theorems~\cite{menshikov,ab,av,dct}. Configurations are elements of \(\{0,1\}^Q\), an edge being \emph{open} if erased. For increasing events \(A_1,\dots,A_k\), \(A_1\dc\cdots\dc A_k\) is the event that there are pairwise disjoint sets \(W_1,\dots,W_k\) of open edges such that every configuration in which \(W_i\) is open lies in \(A_i\); for increasing events this is the iterated disjoint occurrence of~\cite[p.~37]{grimmett}.

\begin{lemma}[van den Berg--Kesten~\cite{bk}; {\cite[Theorem~(2.12), (2.14), p.~38]{grimmett}}]\label{lem:bk}
For increasing events \(A_1,\dots,A_k\) on a finite product space, \(\PP(A_1\dc\cdots\dc A_k)\le\prod_{i=1}^k\PP(A_i)\).
\end{lemma}

\section{The contracted graph and the decomposition lemma}\label{sec:decomposition}

Here \(G=(V,Q)\) is any finite loopless multigraph, \(\partial\), \(\cZ=\cZ(G)\) and chains are as in Section~\ref{sec:setting}, \(\cB\subseteq\cZ\) is any subspace (of \emph{trivial} cycles), and \(R\subseteq Q\).

\begin{definition}\label{def:contraction}
The \emph{clusters} of \(R\) are the vertex sets of the connected components of \((V,R)\), singletons included; \(K(v)\) is the cluster of \(v\). The multigraph \(G/R\) has the clusters as vertices and the edges of \(Q\setminus R\) as edges, the edge \(\{a,b\}\) joining \(K(a)\) and \(K(b)\); it is a loop if \(K(a)=K(b)\). A \emph{simple cycle of length \(m\ge1\)} of \(G/R\) consists of pairwise distinct clusters \(K_1,\dots,K_m\) and pairwise distinct edges \(f_1,\dots,f_m\in Q\setminus R\) such that \(f_i\) joins \(K_i\) and \(K_{i+1}\) (indices modulo \(m\)); for \(m=1\) it is a loop and for \(m=2\) a pair of parallel edges. We identify it with its edge set \(\bar\gamma=\{f_1,\dots,f_m\}\).

A \emph{lift} of \(\bar\gamma\): write \(f_i=\{x_i,y_i\}\) with \(x_i\in K_i\), \(y_i\in K_{i+1}\), choose paths \(\pi_i\) of edges of \(R\) inside \(K_{i+1}\) from \(y_i\) to \(x_{i+1}\) (\(x_{m+1}=x_1\)), and let \(Z\) be the chain of the closed walk \(x_1\xrightarrow{f_1}y_1\xrightarrow{\pi_1}x_2\xrightarrow{f_2}\cdots\xrightarrow{f_m}y_m\xrightarrow{\pi_m}x_1\). Then \(Z\in\cZ\) and \(Z\setminus R=\bar\gamma\).
\end{definition}

We use the hypothesis
\begin{equation}\label{eq:HR}\tag{H\(_R\)}
\text{every cycle } z\in\cZ \text{ with } z\subseteq R \text{ is trivial.}
\end{equation}
Under~\eqref{eq:HR} two lifts of the same \(\bar\gamma\) differ by a cycle contained in \(R\), so whether a lift is trivial does not depend on the choices; we then say that \(\bar\gamma\) has a \emph{nontrivial lift} if its lifts are not in \(\cB\).

\begin{lemma}[Veblen~\cite{veblen}]\label{lem:veblen}
The edge set of a multigraph in which every vertex has even degree (loops counted twice) is a disjoint union of edge sets of simple cycles.
\end{lemma}

\begin{proof}
Remove a loop if there is one. Otherwise every vertex of positive degree has degree at least \(2\); a path \(K_0g_1K_1\cdots g_\ell K_\ell\) with distinct vertices and \(\ell\ge1\) that cannot be extended has a second edge \(g\ne g_\ell\) at \(K_\ell\), whose other end is some \(K_j\) with \(j<\ell\), and \(K_jg_{j+1}\cdots g_\ell K_\ell gK_j\) is a simple cycle. Removing a simple cycle keeps all degrees even; induct on the number of edges.
\end{proof}

\begin{lemma}[Decomposition]\label{lem:decomposition}
Let \(E\subseteq Q\), let \(C\) minimize \(|C\setminus R|\) among all chains with \(\partial C=\partial E\), and assume~\eqref{eq:HR}. If \(D:=E+C\notin\cB\), then there is a simple cycle \(\bar\gamma\) of \(G/R\) with \(\bar\gamma\subseteq D\setminus R\), a nontrivial lift, and \(|E\cap\bar\gamma|\ge|\bar\gamma|/2\).
\end{lemma}

\begin{proof}
\emph{Step 1: \(D\setminus R\) is an even subgraph of \(G/R\).} We have \(D\in\cZ\). Fix a cluster \(K\). The edges of \(G/R\) at \(K\) that are not loops are exactly the edges of \(Q\) with one end in \(K\), and none of them lies in \(R\). Hence the degree of \(K\) in \(D\setminus R\), with loops counted twice, is congruent modulo \(2\) to the number of edges of \(D\) with exactly one end in \(K\). As \(G\) has no loops, this number is \(\sum_{v\in K}\deg_D(v)-2\,\#\{f\in D:\text{both ends in }K\}\), which is even.

\emph{Step 2: decomposition.} By Lemma~\ref{lem:veblen}, \(D\setminus R=\bar\gamma_1\sqcup\cdots\sqcup\bar\gamma_k\) with simple cycles \(\bar\gamma_j\) of \(G/R\). Let \(Z_j\) be lifts. The cycle \(D':=D+\sum_jZ_j\) satisfies \(D'\setminus R=(D\setminus R)+\sum_j\bar\gamma_j=\emptyset\), so \(D'\subseteq R\) and \(D'\in\cB\) by~\eqref{eq:HR}. As \(D\notin\cB\), some \(Z_j\notin\cB\).

\emph{Step 3: minimality.} For every \(j\), \(C':=C+Z_j\) satisfies \(\partial C'=\partial E\), hence \(|C\setminus R|\le|C'\setminus R|=|C\setminus R|-|C\cap\bar\gamma_j|+|\bar\gamma_j\setminus C|\). Since \(\bar\gamma_j\subseteq E+C\), every edge of \(\bar\gamma_j\) lies in exactly one of \(E\) and \(C\); thus \(\bar\gamma_j\setminus C=E\cap\bar\gamma_j\), \(C\cap\bar\gamma_j=\bar\gamma_j\setminus E\), and \(|\bar\gamma_j|-|E\cap\bar\gamma_j|\le|E\cap\bar\gamma_j|\).
\end{proof}

Step 3 is the minimality argument of~\cite[eqs.~(49)--(50)]{dklp}, applied to a lift. The lemma uses no probability and holds for every minimizer \(C\).

\section{Counting nontrivial simple cycles on the torus}\label{sec:counting}

Back on \(\T_L\) with \(\cB=\operatorname{span}\{\partial p\}\) and \(R\) as in (N1), let \(\cG:=\{K(y)\subseteq B_r(y)\text{ for every }y\in V\}\).

\begin{lemma}\label{lem:smallclusters}
\textup{(a)} \(\PP(\cG^c)\le L^2\theta_e(r)\). \textup{(b)} On \(\cG\), hypothesis~\eqref{eq:HR} holds.
\end{lemma}

\begin{proof}
(a) Suppose \(K(y)\not\subseteq B_r(y)\). Follow a path of erased edges from \(y\) to a vertex outside \(B_r(y)\) and stop at the last vertex \(v\) before it first leaves the box. The part up to \(v\) is a path in \(G_y\), and \(v=\iota_y(a)\) with \(|a|_\infty=r\) by Lemma~\ref{lem:boxes}(ii). So \(y\) is joined by erased edges of \(G_y\) to \(\iota_y(\partial\Lambda_r)\). By Lemma~\ref{lem:boxes}(i) and (N1) this event has probability \(P_e(0\conn\partial\Lambda_r\text{ inside }\Lambda_r)=\theta_e(r)\), since a path from \(0\) to \(\partial\Lambda_r\) has an initial segment inside \(\Lambda_r\) ending on \(\partial\Lambda_r\). Take a union bound over \(y\).

(b) A cycle \(z\subseteq R\) is, by Lemma~\ref{lem:veblen}, a disjoint union of simple cycles of \(\T_L\), each of them a closed walk inside one cluster \(K\subseteq B_r(y)\), \(y\in K\). By Lemma~\ref{lem:boxes}(iii) each of these lies in \(\cB\), and so does \(z\).
\end{proof}

On \(\cG\) let \(N_m\) be the number of simple cycles of \(\T_L/R\) of length \(m\) with a nontrivial lift.

\begin{lemma}[Counting]\label{lem:counting}
For \(L\ge4\), \(m\ge1\) and every \(s\ge0\),
\[
\E\bigl[\one_\cG\,N_m\bigr]\ \le\ L^2\eu^{-sL}\bigl(4\eu^s\chi_s(e)\bigr)^m .
\]
\end{lemma}

\begin{proof}
\emph{Codes.} A \emph{code} is a tuple \(\sigma=(x_1;u_1,\delta_1;\dots;u_m,\delta_m)\) with \(x_1\in V\), \(u_i\in\cU\), \(\delta_i\in\Lambda_r\). It defines \(y_i:=x_i+u_i\), \(x_{i+1}:=y_i+\delta_i\), \(W(\sigma):=\sum_{i=1}^m(u_i+\delta_i)\in\Z^2\), and the increasing events \(A_i(\sigma)\) that \(y_i\) is joined to \(\iota_{y_i}(\delta_i)=x_{i+1}\) by erased edges of \(G_{y_i}\). By Lemma~\ref{lem:boxes}(i), \(\PP(A_i(\sigma))=P_e(0\conn\delta_i\text{ inside }\Lambda_r)\le\tau_e(\delta_i)\).

\emph{Assigning codes.} On \(\cG\), list each simple cycle \(\bar\gamma\) counted by \(N_m\) as \(K_1,f_1,\dots,K_m,f_m\) with \(f_i=\{x_i,y_i\}\), \(x_i\in K_i\), \(y_i\in K_{i+1}\), and assign to it the code with \(u_i\) representing \(y_i-x_i\) and \(\delta_i:=\iota_{y_i}^{-1}(x_{i+1})\). This is well defined since \(x_{i+1}\in K(y_i)\subseteq B_r(y_i)\) on \(\cG\), and distinct cycles receive distinct codes. Two properties hold.

(1) \emph{\(A_1(\sigma)\dc\cdots\dc A_m(\sigma)\) occurs.} Choose paths \(\pi_i\) of erased edges inside \(K_{i+1}\) from \(y_i\) to \(x_{i+1}\). Their vertices lie in \(K_{i+1}\subseteq B_r(y_i)\), so their edges belong to \(G_{y_i}\) and \(\pi_i\) witnesses \(A_i(\sigma)\); if \(x_{i+1}=y_i\), then \(\pi_i=\emptyset\) and \(A_i(\sigma)\) is the sure event. The clusters \(K_2,\dots,K_m,K_1\) are pairwise distinct, hence vertex-disjoint, so the \(\pi_i\) are pairwise disjoint sets of open edges.

(2) \emph{\(W(\sigma)\in L\Z^2\setminus\{0\}\).} Lift the closed walk of Definition~\ref{def:contraction} built from these \(\pi_i\), starting at \(\tilde x_1\in\varpi^{-1}(x_1)\). The step \(f_i\) adds \(u_i\), and by Lemma~\ref{lem:boxes}(iii), applied with \(y=y_i\) and \(a_0=0\), the lift of \(\pi_i\) adds \(\delta_i\). So the lift ends at \(\tilde x_1+W(\sigma)\), and since the lift \(Z\) is nontrivial, Lemma~\ref{lem:lift} gives \(W(\sigma)=Lw\) with \(w\ne0\).

\emph{Applying BK.} Consequently \(\one_\cG N_m\le\sum_{\sigma}\one[A_1(\sigma)\dc\cdots\dc A_m(\sigma)]\), summed over codes with \(W(\sigma)\in L\Z^2\setminus\{0\}\), and Lemma~\ref{lem:bk} gives \(\E[\one_\cG N_m]\le\sum_{\sigma}\prod_i\tau_e(\delta_i)\) over the same codes.

\emph{Weights.} If \(W\in L\Z^2\setminus\{0\}\), then \(L\le|W|_1\le\sum_i(|u_i|_1+|\delta_i|_1)=m+\sum_i|\delta_i|_1\), so \(1\le\exp\bigl(s(m+\sum_i|\delta_i|_1-L)\bigr)\) for every \(s\ge0\). Inserting this factor, dropping the constraint on \(W\) and letting each \(\delta_i\) range over \(\Z^2\),
\[
\E[\one_\cG N_m]\le \eu^{-sL}\sum_{x_1\in V}\ \prod_{i=1}^m\Bigl(\sum_{u_i\in\cU}\ \sum_{\delta_i\in\Z^2}\eu^{s}\eu^{s|\delta_i|_1}\tau_e(\delta_i)\Bigr)=L^2\eu^{-sL}\bigl(4\eu^s\chi_s(e)\bigr)^m.\qedhere
\]
\end{proof}

The decreasing event \(\cG\) only serves to produce local witnesses, each inside a box isomorphic to a box of \(\Z^2\) and inside its own cluster; it stays outside the BK inequality.

\begin{lemma}\label{lem:binomial}
Let \(X_1,\dots,X_m\) be independent Bernoulli variables with parameters at most \(q\le1/2\). Then \(\PP(\sum_iX_i\ge m/2)\le(4q(1-q))^{m/2}=\rho(q)^m\), where \(\rho(q):=2\sqrt{q(1-q)}\).
\end{lemma}

\begin{proof}
The event is increasing, so by monotone coupling we may take all parameters equal to \(q\). For \(k\ge m/2\), \(q^k(1-q)^{m-k}=(q(1-q))^{m/2}(q/(1-q))^{k-m/2}\le(q(1-q))^{m/2}\), and \(\sum_k\binom mk\le2^m\).
\end{proof}

\section{Proofs of Theorem~\ref{thm:main} and Proposition~\ref{prop:converse}}\label{sec:proofs}

\begin{proposition}\label{prop:zpart}
Let \(L\ge4\), \(0\le e<1/2\) and \(0\le q\le1/2\). Let \(R\) be as in (N1), and let \(E\subseteq Q\) be a random chain such that, conditional on \(R\), the events \(\{f\in E\}\), \(f\notin R\), are independent with probabilities at most \(q\); the part \(E\cap R\) is arbitrary. Let \(C\) be any minimizer of \(|C\setminus R|\) subject to \(\partial C=\partial E\). If \(s\in(0,c/2)\), with \(c=c(e)\) from Lemma~\ref{lem:kesten}, satisfies \(\vartheta:=4\rho(q)\eu^s\chi_s(e)<1\), then
\[
\PP(E+C\notin\cB)\ \le\ 2L^2\eu^{-c(\lfloor L/2\rfloor-1)}+L^2\eu^{-sL}\,\frac{\vartheta}{1-\vartheta}.
\]
If \(8\sqrt{q(1-q)}\,\chi(e)<1\), such an \(s\) exists.
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:smallclusters}(b), \eqref{eq:HR} holds on \(\cG\), so by Lemma~\ref{lem:decomposition}, \(\{E+C\notin\cB\}\cap\cG\subseteq\bigcup_{\bar\gamma\in\Gamma(R)}\{|E\cap\bar\gamma|\ge|\bar\gamma|/2\}\), where \(\Gamma(R)\) is the set of simple cycles of \(\T_L/R\) with a nontrivial lift. The event \(\cG\) and the set \(\Gamma(R)\) are functions of \(R\), every \(\bar\gamma\in\Gamma(R)\) consists of non-erased edges, and the inclusion holds for every realization, whatever \(E\cap R\) and the choice of minimizer. Conditioning on \(R\) and applying Lemma~\ref{lem:binomial} to each \(\bar\gamma\),
\[
\PP(E+C\notin\cB)\le\PP(\cG^c)+\E\Bigl[\one_\cG\sum_{\bar\gamma\in\Gamma(R)}\rho(q)^{|\bar\gamma|}\Bigr]=\PP(\cG^c)+\sum_{m\ge1}\rho(q)^m\,\E[\one_\cG N_m].
\]
Lemmas~\ref{lem:smallclusters}(a), \ref{lem:kesten} and~\ref{lem:counting} bound the right side by \(2L^2\eu^{-cr}+L^2\eu^{-sL}\sum_{m\ge1}\vartheta^m\). Finally, \(4\rho(q)=8\sqrt{q(1-q)}\), and \(\eu^s\chi_s(e)\downarrow\chi(e)\) as \(s\downarrow0\) (Lemma~\ref{lem:kesten}), so \(\vartheta<1\) for small \(s>0\) when \(8\sqrt{q(1-q)}\chi(e)<1\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Under (N1)--(N3), conditional on \(R\) the \(Z\) components of the errors on distinct non-erased qubits are independent, each nontrivial with probability \(p_Z\le p\), and likewise for the \(X\) components with \(p_X\le p\). Proposition~\ref{prop:zpart} with \(q=p\) applies to the \(Z\) part, and, through the dual torus (Section~\ref{sec:model}), to the \(X\) part. With \(s\) as there and \(\lfloor L/2\rfloor-1\ge L/2-2\), the minimum-weight decoder fails with probability at most \(2(2\eu^{2c}L^2\eu^{-cL/2}+L^2\eu^{-sL}\vartheta/(1-\vartheta))\le aL^2\eu^{-\kappa L}\) with \(\kappa:=\min(c/2,s)\) and \(a:=4\eu^{2c}+2/(1-\vartheta)\). The maximum-likelihood decoder does at least as well, and~\eqref{eq:pstar} was derived after the statement of the theorem.
\end{proof}

For the converse we use the space \(\cZ^*:=\cB^\perp=\{x:\ x\cdot\partial p=0\text{ for all }p\}\) of dual cycles (even subgraphs of the dual torus). Then \(\cZ=(\cB^*)^\perp\), because \(z\) is a cycle if and only if \(z\cdot\mathrm{star}(v)=0\) for all \(v\); moreover \(\cB^*\subseteq\cZ^*\), since a star meets every plaquette boundary in \(0\) or \(2\) edges, and \(c_1,c_2\in\cZ^*\). For \(S\subseteq Q\) let \(\F^S\) be the chains supported in \(S\), and let \(R^c:=Q\setminus R\).

\begin{lemma}\label{lem:duality}
For every \(R\subseteq Q\), \((\cZ\cap\F^R)+\cB=\cZ\cap\bigl(\cZ^*\cap\F^{R^c}\bigr)^\perp\).
\end{lemma}

\begin{proof}
The form \(a\cdot b\) on \(\F^Q\) is nondegenerate, so \(U^{\perp\perp}=U\), \((U+W)^\perp=U^\perp\cap W^\perp\) and \((U\cap W)^\perp=U^\perp+W^\perp\) for subspaces \(U,W\); also \((\F^R)^\perp=\F^{R^c}\). Hence
\[
\bigl((\cZ\cap\F^R)+\cB\bigr)^\perp=(\cB^*+\F^{R^c})\cap\cZ^*=\cB^*+(\F^{R^c}\cap\cZ^*),
\]
using the modular law and \(\cB^*\subseteq\cZ^*\). Taking orthogonal complements gives \((\cB^*)^\perp\cap(\cZ^*\cap\F^{R^c})^\perp=\cZ\cap(\cZ^*\cap\F^{R^c})^\perp\).
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:converse}]
Let \(e>1/2\). Let \(\cG^*\) be the event that every dual cycle \(x\in\cZ^*\) with \(x\subseteq R^c\) lies in \(\cB^*\). The dual edges \(f^*\) with \(f\notin R\) form an i.i.d.\ configuration of density \(1-e<1/2\) on the dual torus, whose trivial cycles are \(\cB^*\) (Section~\ref{sec:model}). Lemmas~\ref{lem:smallclusters} and~\ref{lem:kesten} on the dual torus therefore give \(\PP((\cG^*)^c)\le2L^2\eu^{-c(1-e)(\lfloor L/2\rfloor-1)}\).

On \(\cG^*\) we have \(\cZ^*\cap\F^{R^c}\subseteq\cB^*\), which is orthogonal to \(\cZ\ni h_1\). By Lemma~\ref{lem:duality}, \(h_1=z+b\) with \(z\in\cZ\), \(z\subseteq R\) and \(b\in\cB\). Since \(c_1\in\cZ^*=\cB^\perp\), we get \(z\cdot c_1=h_1\cdot c_1=1\), so \(z\notin\cB\): the erased set contains a nontrivial cycle. Fix one, \(z(R)\), by a deterministic rule.

In the standard erasure model, conditional on \(R\), the \(Z\) components on the erased qubits are independent fair bits, independent of all other components. Hence the map \((E_X,E_Z)\mapsto(E_X,E_Z+z(R))\), applied on \(\cG^*\), preserves the conditional law of the error given \(R\); it also preserves the syndrome, because \(z(R)\in\cZ\). For every value of its internal randomness, a decoder outputs the same correction for both errors, and the two residual \(Z\) parts differ by \(z(R)\notin\cB\), so at most one of the two errors is corrected. As the two errors have the same conditional law given \(R\), and the internal randomness is independent of both, \(\PP(\text{success}\mid R)\le1/2\) on \(\cG^*\). Hence \(\PP(\text{success})\le1/2+\PP((\cG^*)^c)\).
\end{proof}

\section{Cycle codes}\label{sec:cycle}

Let \(G\) be a finite loopless multigraph and \(\cB_G\subseteq\cZ(G)\) a subspace. The \emph{cycle code} \((G,\cB_G)\) is the CSS code with a qubit per edge, an \(X\)-check \(\prod_{f\in\mathrm{star}(v)}X_f\) per vertex, and \(Z\)-checks \(\prod_{f\in b}Z_f\) for \(b\) in a spanning set of \(\cB_G\). A \(Z\) error \(E\) has syndrome \(\partial E\), a correction \(C\) with \(\partial C=\partial E\) succeeds if and only if \(E+C\in\cB_G\), and the \(Z\)-distance is \(d:=\min\{|z|:z\in\cZ(G)\setminus\cB_G\}\). The toric code is \((\T_L,\cB)\) with \(d=L\). A \emph{covering} \(\varphi\colon H\to G\) is a pair of surjections \(\varphi_V\colon V(H)\to V(G)\), \(\varphi_E\colon E(H)\to E(G)\) that preserves incidence and maps the edges at each vertex \(\tilde x\) bijectively onto the edges at \(\varphi_V(\tilde x)\); for transitive \(H\) of degree \(\Delta\), \(G\) is \(\Delta\)-regular. For sequences of graphs covered by \(H\) and converging to it locally, Woolls and Pryadko show that the threshold for the erased set to contain a nontrivial cycle, which is related to the erasure threshold of the code, equals \(p_c(H)\) when the injectivity radius grows faster than \(\ln n\)~\cite[Theorem~8]{wp}.

\begin{lemma}\label{lem:domination}
Let \(\varphi\colon H\to G\) be a covering, \(y\in V(G)\) and \(\tilde y\in\varphi_V^{-1}(y)\). Under bond percolation with the same density on \(G\) and on \(H\), \(|C_G(y)|\) is stochastically dominated by \(|C_H(\tilde y)|\).
\end{lemma}

\begin{proof}
Let \(\tilde\omega\) be percolation on \(H\) and \(\xi\) an independent percolation on \(G\). Explore the cluster of \(y\) in \(G\), keeping discovered vertices \(v\in\mathsf D\) with lifts \(\lambda(v)\in\varphi_V^{-1}(v)\), \(\lambda(y)=\tilde y\). While some unexamined edge \(g\) has an end \(v\in\mathsf D\) (fixed rules for choosing \(g\) and \(v\)), let \(\tilde g\) be the edge at \(\lambda(v)\) with \(\varphi_E(\tilde g)=g\), set \(\omega(g):=\tilde\omega(\tilde g)\), and if \(\omega(g)=1\) and the other end \(u\) of \(g\) is new, add \(u\) with \(\lambda(u)\) the other end of \(\tilde g\). Finally set \(\omega:=\xi\) on unexamined edges. Distinct examined edges read distinct edges of \(H\), and the next edge read is a function of the values read so far; so the exploration has the same law as when run on an i.i.d.\ configuration of \(G\), and since the examined set is determined by the values found on it, \(\omega\) is i.i.d.\ on \(G\). At the end \(\mathsf D=C_G(y;\omega)\), every \(\lambda(u)\) is joined to \(\tilde y\) by \(\tilde\omega\)-open edges, and \(\lambda\) is injective. Hence \(|C_G(y;\omega)|\le|C_H(\tilde y;\tilde\omega)|\).
\end{proof}

\begin{lemma}[Antunovi\'c--Veseli\'c]\label{lem:av}
Let \(H\) be quasi-transitive and \(e<p_c(H)\). There is \(\alpha_e>0\) with \(P_e(|C(x)|\ge n)\le \eu^{-\alpha_en}\) for every vertex \(x\) and \(n\ge1\).
\end{lemma}

This is~\cite[Theorem~3, p.~5]{av}, where \(p_H=p_c\); for \(\Z^d\) see also~\cite[Theorem~(6.75)]{grimmett}. For transitive \(H\), \(\hat\chi_s:=E_e|C(o)|\eu^{s|C(o)|}\) is therefore finite for \(0\le s<\alpha_e\) and decreases to \(\chi_H(e)\) as \(s\downarrow0\).

\begin{proof}[Proof of Corollary~\ref{cor:cycle}]
Fix \(t\) and write \(G=G_t\), \(d=d_t\), \(V=V(G)\), \(\rho=\rho(q)\). Let \(\cG'\) be the event that every erased cluster has fewer than \(d\) vertices; by Lemmas~\ref{lem:domination} and~\ref{lem:av}, \(\PP(\cG'^c)\le|V|\eu^{-\alpha_ed}\). On \(\cG'\), \eqref{eq:HR} holds, because a cycle inside \(R\) is a disjoint union of simple cycles of \(G\), each inside one cluster, with fewer than \(d\) edges, and hence in \(\cB_G\). By Lemma~\ref{lem:decomposition}, a failure on \(\cG'\) yields a simple cycle \(\bar\gamma\) of \(G/R\) of some length \(m\) with \(|E\cap\bar\gamma|\ge m/2\) and a nontrivial lift \(Z\); choosing the \(\pi_i\) without repeated vertices, \(d\le|Z|\le m+\sum_i|\pi_i|\le\sum_i|K_{i+1}|\).

To count such cycles, use codes \(\sigma=(x_1,f_1,\dots,x_m,f_m)\), \(x_i\in V\), \(f_i\) an edge at \(x_i\) with other end \(y_i\), \(x_{m+1}:=x_1\), assigned injectively as in Lemma~\ref{lem:counting}. Inserting \(1\le\exp(s(\sum_i|K(y_i)|-d))\), the number \(N'_m\) of these cycles satisfies
\[
\E[\one_{\cG'}N'_m]\le \eu^{-sd}\sum_\sigma\E\Bigl[\prod_{i=1}^m\eu^{s|K(y_i)|}\one\{y_i\conn_Rx_{i+1}\}\;\one\{K(y_1),\dots,K(y_m)\text{ distinct}\}\Bigr].
\]
Expand \(\eu^{s|K|}=\sum_{k\ge0}w_k\one\{|K|\ge k\}\), \(w_0=1\), \(w_k=\eu^{sk}(1-\eu^{-s})\). Each term is \(\prod_iw_{k_i}\) times the probability that the increasing events \(\{y_i\conn_Rx_{i+1},\,|K(y_i)|\ge k_i\}\) occur with distinct clusters, hence disjointly (witnesses: spanning trees of the clusters). By Lemma~\ref{lem:bk} the expectation is at most \(\prod_ig(y_i,x_{i+1})\) with \(g(y,x):=\E[\eu^{s|K(y)|}\one\{y\conn_Rx\}]\). Now \(g(y_m,x_1)\le\sum_xg(y_m,x)=\E|K(y_m)|\eu^{s|K(y_m)|}\le\hat\chi_s\) by Lemma~\ref{lem:domination}; summing successively over \(f_m\) (\(\Delta\) terms), \(x_m\) (at most \(\hat\chi_s\)), \dots, \(f_1\), \(x_1\) (\(|V|\) terms) gives \(\E[\one_{\cG'}N'_m]\le|V|\eu^{-sd}(\Delta\hat\chi_s)^m\). As in Proposition~\ref{prop:zpart}, choosing \(s\in(0,\alpha_e)\) with \(\vartheta:=\rho\Delta\hat\chi_s<1\), possible since \(2\Delta\sqrt{q(1-q)}\chi_H(e)<1\),
\[
\PP(\text{failure})\le|V(G_t)|\Bigl(\eu^{-\alpha_ed_t}+\eu^{-sd_t}\frac{\vartheta}{1-\vartheta}\Bigr),
\]
which tends to zero because \(|V(G_t)|=2n_t/\Delta\) and \(d_t/\ln n_t\to\infty\).
\end{proof}

For \(H=\Z^2\) this gives a second proof of Proposition~\ref{prop:zpart}, without boxes or lifts to \(\Z^2\) but with a stronger input.

\section{Remarks}\label{sec:remarks}

\begin{remark}[Sanity checks]\label{rem:e0}
(a) At \(e=0\), \(G/R=\T_L\), its simple cycles are self-avoiding polygons, \(\chi(0)=1\), and~\eqref{eq:condition} reads \(p<p_*(0)=(1-\sqrt{15}/4)/2\approx0.0159\). Dennis, Kitaev, Landahl and Preskill count polygons with the connective constant \(\mu_2\approx2.638\) instead of our four choices per step and get \(p<0.0373\)~\cite[eqs.~(65)--(67)]{dklp}; our count is cruder because it ignores self-avoidance.
(b) For \(e>1/2\) the origin percolates with positive probability, and at \(e=1/2\) it reaches distance \(n\) with probability at least \(1/(8n)\)~\cite[Theorem~2, (1.5) and (1.8)]{kesten}; so \(\chi(e)=\infty\) for \(e\ge1/2\) and the theorem is silent there, as it must be by Proposition~\ref{prop:converse}. As \(e\uparrow1/2\), \(\chi(e)\to\infty\)~\cite[Proposition~5]{av} and \(p_*(e)\downarrow0\), in line with the curve of~\cite[Fig.~3]{sbd} ending at \((0.5,0)\). Our bound establishes positivity, not the shape: the numerical threshold at \(e=0\) is about \(0.10\).
(c) If \(d_t\le A\ln n_t\), Section~\ref{sec:cycle} needs at least \(\alpha_eA>1\), and \(\alpha_e\to0\) as \(e\uparrow p_c(H)\); so it covers only \(e\) below some \(e_A<p_c(H)\), as it should: Woolls and Pryadko give evidence that the erasure threshold is then below \(p_c(H)\) in several families~\cite{wp}.
\end{remark}

\begin{remark}[Correlated erasures]\label{rem:correlated}
Independence of the erasures enters through BK and through Kesten's theorem, and it cannot be dropped. If each row \(h_1+(0,b)\) is erased as a whole with probability \(e'\), independently, a whole row is erased with probability \(1-(1-e')^L\to1\), and the last paragraph of the proof of Proposition~\ref{prop:converse} shows that every decoder then succeeds with probability at most \(1/2+o(1)\), for every \(p\), although each qubit is erased with probability at most \(e'\).
\end{remark}

\begin{remark}[Explicit constants]
For \(e<1/3\), a union bound over self-avoiding paths gives \(\chi(e)\le(1+e)/(1-3e)\), so \(p_*(0.1)\ge0.0063\) and \(p_*(0.2)\ge0.0017\); at such \(e\) the annealed bound of~\cite{dkp} is better (\(p<0.017\) at \(e=0.1\)), and the content of Theorem~\ref{thm:main} beyond annealed methods is the range \(1/\mu_2\le e<1/2\) (Section~\ref{sec:intro}). There \(\chi(e)\le|S|/(1-\varphi_e(S))\) for any finite \(S\ni0\) whose finite-volume quantity \(\varphi_e(S)\) of~\cite[p.~3]{dct} is below \(1\), and such \(S\) exist for every \(e<1/2\)~\cite[pp.~2, 7]{dct}; so \(p_0(e)\) is bounded below by a finite computation.
\end{remark}

\begin{remark}[Scope and a numerical check]
Only minimality of \(C\) is used, so approximate decoders such as union-find are not covered; \(e=1/2\) is open. A script distributed with the paper computes exact minimum-weight corrections on tori with \(L\le12\) and \(e\in[0.15,0.45]\) and checks Steps~1--3 of Lemma~\ref{lem:decomposition} and properties (1)--(2) in the proof of Lemma~\ref{lem:counting}: over \(2845\) samples with \(1473\) decoding failures, \(185\) of them on \(\cG\), no check failed.
\end{remark}

\end{document}